\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}

\title{Exact Exceptional-Height Counts at the One-Tenth Cutoff in a Divisor Identity}
\author{Ranbaixin}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We count the distinct heights at which the divisor identity associated with MathOverflow 516332 fails above the cutoff $k=\lceil m^2/10\rceil$. For $m>1$ with every prime divisor congruent to $1\bmod 4$, the failure set consists of one square height and the union of two explicitly counted families. The families can overlap; we bound their intersection by the number of positive divisors of $2(m^2+8)$. The emphasis is the exact finite decomposition and explicit error bound, not a new leading asymptotic. A pinned Lean formalization accompanies the result.
\end{abstract}
\section{The exact count}
Write \(b(n,m)\) for the number of pairs of nonnegative integers satisfying \(n^2-4y(y+m)=x^2\). Throughout, \(m>0\) and every prime divisor of \(m\) is \(1\bmod 4\), so \(m\) is odd. Let \(F(m,k)\) count the distinct integers \(n\ge k\) for which \(\tau(n^2+m^2)\ne 2b(n,m)\). This is finite by the original identity above \(m^2/2\). We specialize first to \(k=\lceil m^2/10\rceil=(m^2+9)\mathbin{\mathrm{div}}10\). The range \(m=1\) has \(k=1\) and no failures. Take \(m>1\) below.

By the \href{https://github.com/Ranbaixin/mo-516332/blob/e54e2b3fd69b2e589341c1750a662424e536644a/exceptional-heights.md}{discrepancy identity}, a failure is exactly a square norm or an omitted representation \(u^2+v^2=n^2+m^2\) with \(u\ge0\), \(v\) odd and \(0<v<m\). Indeed the correction for a square is odd while the omission term is even. Then \(u>n\) in any omission and \(u\equiv n\pmod2\), so \(u=n+2a\) for a positive integer \(a\). Conversely each height in \[
 A_a=\{n\ge k:\exists v\text{ odd},\quad 0<v<m,\quad 4a(n+a)+v^2=m^2\}
\] gives such a representation. Necessarily \(4ak<m^2\), so only \(a=1,2\) can occur. All these heights lie strictly below \(s=\lfloor m^2/2\rfloor\) since \(4(n+1)<m^2\).

At a square norm the gap \(d=\sqrt{n^2+m^2}-n\) is a positive integer with \(d(2n+d)=m^2\). Thus \(d\mid m^2\) and \(2dk<m^2\), forcing \(d<5\). Neither 2 nor 3 divides \(m\), leaving only 1. Conversely \(s=(m^2-1)/2\ge k\) and \(s^2+m^2=(s+1)^2\). The failure set is therefore \(\{s\}\sqcup(A_1\cup A_2)\). In particular \[
 F(m,k)+|A_1\cap A_2|=1+|A_1|+|A_2|.
\] The intersection can be nonempty. For \(m=37,n=159\) the two witnesses are 27 and 9.

Set \(t=(m-v)/2\). Then \(1\le t\le(m-1)/2\) and \(t(m-t)=a(n+a)\). Conversely each such \(t\) with \(a\mid t(m-t)\) and \(t(m-t)\ge a(k+a)\) gives \(n=t(m-t)/a-a\) and \(v=m-2t\). The positive \(v\) is unique at each height for fixed \(a\), so this is a bijection. For \(a=1,2\) divisibility is automatic because the two factors have different parity. For \(R_a=m^2-4a(k+a)\), put \(r_a=\lfloor\sqrt{\max(0,R_a)}\rfloor\). The admissible coordinates are precisely the positive odds through \(r_a\), even when \(R_a\le0\), since \(v^2\ge1\). Thus \[
 |A_a|=\left\lfloor (r_a+1)/2\right\rfloor.
\] For \(z=m\sqrt{(5-2a)/5}\), one has \(0\le z^2-\max(0,R_a)\le 4a(a+1)\le24\), hence \(r_a\le z\le r_a+6\). Since \(2|A_a|\in\{r_a,r_a+1\}\), the rounding error from \(z/2\) is at most 3.

\section{A single divisor encodes an overlap}\label{a-single-divisor-encodes-an-overlap}

Eliminating \(n\) yields \(2v^2-w^2=m^2+8\) for the two witnesses. Write \(X=2v,Y=w,Q=2(m^2+8)\). Divide both coordinates by their gcd \(g\) to get a primitive point \((x,y)\) with \(x^2=2y^2+q\), \(q=Q/g^2\). A prime dividing both \(y\) and \(q\) would divide \(x\), so \(r=x/y\bmod q\) exists and \(r^2\equiv2\bmod q\). Modulo 1 use the unique residue.

For each represented \(q\), fix a primitive reference point \((u,z)\). Write \(A=xz,B=uy\), and put \[
 d=\gcd(q,A+qB-B),\qquad e=q/d.
\] Since \(q\mid(A-B)(A+B)\), cancellation of the gcd gives \(d\mid A-B\) and \(e\mid A+B\). These are the two choices of sign relative to \(u/z\). A common prime \(p\mid d,e\) divides \(2xz\) and \(q\). Since both denominators are units, an odd such prime would divide \(x\) and therefore \(2y^2\), impossible. If \(p=2\) then \(4\mid Q\), impossible for odd \(m\). Thus \(\gcd(d,e)=1\).

Assign the divisor \(gd\mid Q\). It recovers \(g=\gcd(gd,Q/(gd))\) and then \(d,e\). Two points with this divisor have identical slopes modulo both \(d,e\) and hence modulo \(q\). Equivalently, \(q\mid xy'-x'y\), giving \(Q\mid XY'-X'Y\). Both nonnegative products are below \(2m^2<Q\). Equality of the products and the norm equations imply \(Q(Y'^2-Y^2)=0\), so \(Y=Y'\), and this determines the height. This proves \[
 |A_1\cap A_2|\le \tau(Q),\qquad
 |F(m,k)-cm|\le 7+\tau(Q),\quad c=(\sqrt{3/5}+\sqrt{1/5})/2.
\]

For any integer \(j\ge1\) and \(N>0\), \(\tau(N)^j\le(j^j)^{2^j}N\). In fact \((e+1)^j\le p^e\) at primes \(p\ge2^j\) by \(e+1\le2^e\). At smaller primes, \(e+1\le j(\lfloor e/j\rfloor+1)\le j2^{\lfloor e/j\rfloor}\) gives \((e+1)^j\le j^j p^e\). Multiplication proves the bound. Taking \(j>2/\varepsilon\) and using \(Q\le18m^2\) gives error \(O_\varepsilon(m^\varepsilon)\) through all admissible integers, including composites.

\section{Formalization}\label{formalization}

The exact classification and counting statements are proved in \href{https://github.com/Ranbaixin/mo-516332/blob/ffd0d66f2ddf180ddc6f059ee0880a80447f374a/Tenth.lean}{Tenth.lean}. The injection and divisor bound appear in \href{https://github.com/Ranbaixin/mo-516332/blob/ffd0d66f2ddf180ddc6f059ee0880a80447f374a/TenthOverlap.lean}{TenthOverlap.lean}. The rounding and uniform subpower error are in \href{https://github.com/Ranbaixin/mo-516332/blob/ffd0d66f2ddf180ddc6f059ee0880a80447f374a/TenthEstimate.lean}{TenthEstimate.lean}. The compared declarations in \href{https://github.com/Ranbaixin/mo-516332/blob/ffd0d66f2ddf180ddc6f059ee0880a80447f374a/TenthSolution.lean}{TenthSolution.lean} use the problem's original integer-pair count and the explicitly defined one-tenth cutoff.

\section{Relation to the prior version}\label{relation-to-the-prior-version}

The \href{https://mathoverflow.net/questions/516332/number-of-divisors-of-n2-m2-from-number-of-solutions-to-n2-4yym-x2}{original MathOverflow discussion} includes the completion-of-the-square and Gaussian-integer approach from the answerer ``that is.'' The \href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-12-000049&version=1}{earlier Palomar entry (v1)} and its \href{https://github.com/Ranbaixin/mo-516332/blob/e54e2b3fd69b2e589341c1750a662424e536644a/exceptional-heights.md}{accompanying note} give the pointwise discrepancy identity and a general quadratic-cutoff asymptotic from which the one-tenth leading term already follows. See also the corresponding formula in \href{https://mathworld.wolfram.com/DivisorFunction.html}{MathWorld's Divisor Function entry}. The present manuscript isolates the exact two-family count and overlap estimate at the one-tenth cutoff, together with a Lean proof of the explicit error bound.

\section{AI disclosure}\label{ai-disclosure}

Ranbaixin directed the project. According to the \href{https://github.com/Ranbaixin/mo-516332/blob/ffd0d66f2ddf180ddc6f059ee0880a80447f374a/README.md}{pinned project record}, OpenAI Codex (GPT-6.3 Astra) developed the one-tenth derivation and Lean proofs; a separate Codex run (GPT-6.2 Sol) was used for replay, integer regressions, statement adaptation, and release packaging. The present TeX draft was prepared from the pinned public proof note with AI assistance.
\end{document}